\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.0in,top=.87in,bottom=.88in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,fancyhdr,xcolor,tikz}
\definecolor{ink}{RGB}{30,67,83}
\definecolor{amber}{RGB}{156,76,24}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Mark Gladden},pdftitle={Identifying a sheared layer lattice from anonymous doublets with one faulty station}]{hyperref}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\lead}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Identifying a sheared layer lattice from\\[3pt] anonymous doublets with one faulty station\par}
\smallskip
{\normalsize Mark Gladden\par}
{\small EQP AI, independent research laboratory\par}
\smallskip
{\small November 2026, revised December 2026}
\end{center}
\begin{abstract}
An ideal layer-selective station returns the first three cumulants of unresolved pairs of lines, but neither the ranks of the pairs nor their relative intensities. Can a finite number of stations identify the geometry of a sheared periodic specimen if one station can return arbitrary data? On a nonempty open chart near a specified geometry, six optical stations are necessary and sufficient on two prescribed layers; five suffice and are necessary with freely chosen layers. With one separately trusted, off-center squared-range reading at zero raw tolerance, four optical stations suffice and three cannot suffice. The counts follow from an exact reduction: two honest fits to one station agree in normalized pose and motif whenever twelve observed triples are genuine in both, even with different rank assignments, arbitrary positive limb weights and unrelated electronics. An arithmetic interpolation argument resolves the case where distinct rank sets have translated squared ranks. At such an ambiguity the geometry is determined but the rank labels and blur need not be. The rank test uses the recovered position of the isolated site, not the scanner position. These are exact station counts, not optimal counts of individual peaks, photons or range samples.
\end{abstract}

\section{The design question}
Suppose two candidate specimens both explain a tape with at most one bad station. If neither fit knows which station failed, two distinct stations can disappear from their common evidence. Adding more peaks at the remaining stations does not repair a missing geometric direction. Conversely, adding a different kind of sensor may repair it, but only if the new reading measures a quantity that cannot be reabsorbed into an electronic offset.

Here the specimen has four unknowns: pitch scale, origin, shear and motif displacement. Each honest optical station recovers the last and one affine function of the other three; an exact calibrated range to a single site supplies a different affine constraint once its side is known. Table~\ref{tab:main} states the outcome. It is not a dimension count: both the row inverse and the construction of physically realizable indistinguishable records under rank loss require proof.
\begin{table}[h]
\centering\small
\begin{tabular}{@{}lcl@{}}\toprule
Allowed optical layers & Optical stations & Additional trusted data\\\midrule
Two prescribed & 6 & None\\
Freely chosen & 5 & None\\
Two; three stations on layer 0, one on layer 1 & 4 & One exact squared-range row on layer 1\\\bottomrule
\end{tabular}
\caption{Sharp numbers for the one-fault optical model. The mixed design uses a separately trusted raw row at $\zeta=0$. The last lower bound holds even if the three rival optical placements are unrestricted.}\label{tab:main}
\end{table}

\section{Specimen, honest data and the identification target}\label{sec:model}
Choose known axes, a layer origin, unit vertical spacing and a known seed $0<h<1$. For $a>0$, $m,k,r\in\R$, the sites are $(p_{\ell n\sigma},\ell)$, where
\begin{equation}\label{eq:lattice}
 p_{\ell n\sigma}=m+k\ell+a\{2n+\sigma(h+r)\},
 \qquad \ell,n\in\Z,\quad \sigma=\pm1.
\end{equation}
We work near $(a,m,k,r)=(1,0,0,0)$. Define
\begin{equation}\label{eq:pose}
 \theta=(\gamma,v,b)=(m/a,k/a,1/a),\qquad
 u(\ell,z)=(1,\ell,-z),\qquad t_i=u(\ell_i,z_i)\theta .
\end{equation}
Dots between rows and columns denote the usual pairing. The station coordinates $(\ell_i,z_i)$ are labelled and calibrated; integer ranks within the station are not. Before electronic calibration, the modeled line energy is squared horizontal displacement within the selected layer. The station is not a powder diffractometer. At the seed $t_i=-z_i$; install on the same side with positive, sufficiently small $-z_i$, then restrict the specimen chart. This is the meaning of \emph{near the fold}: at zero displacement from the layer center the two electronic line energies coincide.

\lead{Optical head}
A fixed finite set $D\subset\Z$ specifies the possible ranks. With $x=h+2n$, pair the two sites $m+k\ell\pm a(x+r)$. The negative limb uses cell index $-n$ in \eqref{eq:lattice}. A positive gain $g$ and additive zero applied to squared distance give midpoint and signed half-separation
\[
 M=A(x+r)^2+B,\qquad F=2At(x+r),\qquad A=ga^2>0.
\]
The term $At^2$, instrumental zero and kernel mean are absorbed into $B$. Each station may have its own $A,B$ and common blur kernel. On one component let the normalized limb weights be $(1+w)/2,(1-w)/2$ with $|w|<1$. Its shift and internal variance are $J=Fw$ and $W=F^2-J^2>0$. If the two-valued deviation takes values $\pm F$, its first and third raw moments are $J$ and $F^2J$. Subtracting its mean gives third cumulant $-2WJ$. Additivity under common convolution now gives the observed triple
\begin{equation}\label{eq:triple}
 (Y,V,Z)=(M+J,\ s+W,\ q-2WJ).
\end{equation}
Here $s,q$ are the common kernel variance and third cumulant. An upper uniqueness proof allows arbitrary real $s,q$; this enlargement does not assert that every pair is physically realizable. For existence and counterexamples one common symmetric positive-variance kernel per honest row suffices. All weights may vary separately from peak to peak. The observable is a \emph{joint} population triple for each retained complete component; component separation and availability of such summaries are assumptions on the acquisition. No method to extract them from photon data is presumed.

\lead{Anonymous slots}
Of $N$ reported slots a fit accepts $H$ distinct positions and injectively assigns them to $H$ distinct members of $D$. Each accepted slot satisfies \eqref{eq:triple}. Neither the map to positions nor the map to ranks is known. Unaccepted triples carry no condition. Different fits may choose different slots, ranks and weights. In general require every allowed pair of accepted-position masks to overlap in at least twelve positions, or explicitly supply that overlap for the particular two fits compared. Merely knowing that each contains twelve entries is not enough. A whole-station fault is separate: on that station \emph{all} triples may be replaced.

\lead{Identifiability}
One tape consists of the array at every station and, in the mixed design of Theorem~\ref{th:rank} and Corollary~\ref{th:counts}, one additional trusted raw record at tolerance $\zeta=0$. A fit uses one $(\theta,r)$ for all of it, may choose row-specific nuisance quantities and may exempt at most one optical station. A design identifies the geometry if every pair of fits to \emph{the same tape} in the specified chart have the same $(\theta,r)$. This also gives $a=1/b$, $m=\gamma/b$, $k=v/b$. We identify the given laboratory presentation on its chart, not a primitive cell up to arbitrary reindexing. At $h=1/2,r=0$ the displayed horizontal cell can itself be nonprimitive.

\section{A trusted range row and the optical rank test}\label{sec:rank}
What does a raw row measure? Let its calibrated reader be $(X_0,Y_0)$; it reports a set of squared ranges. At cut $C=W_0^2$ and tolerance $\zeta\ge0$, the rule is bilateral:
\begin{align*}
 &Q\text{ true},\ Q\le C \quad\Longrightarrow\quad
    \exists u\text{ reported},\ u\le C+\zeta,\ |u-Q|\le\zeta;\\
 &u\text{ reported},\ u\le C+\zeta \quad\Longrightarrow\quad
    \exists Q\text{ true},\ |u-Q|\le\zeta .
\end{align*}
A report need not be assigned bijectively; high padding is unconstrained. Suppose on the whole chart a designated cell $(j,n,\sigma)$ is inside the cut, every other site has range above $C+2\zeta_0$, and $p=p_{jn\sigma}$ stays on a prescribed side of $X_0$ with $|p-X_0|\ge d_0>0$. For two fits with $0\le\zeta\le\zeta_0$, the first forward guard produces a low report. The second reverse guard can only explain it by the designated cell. Thus $|Q'-Q|\le2\zeta$; factor the difference of the two squares, with common vertical term, to obtain $|p'-p|\le\zeta/d_0$. At zero error $p'=p$. Conversely, when $p'=p$ the singleton true range passes both guards in both worlds. An empty list of low reports cannot pass. This argument neither discards a contradictory low report nor turns every range into a signed displacement. The bound for $\zeta>0$ concerns the raw site coordinate only. The mixed exact rank criterion below uses $\zeta=0$.

For the concrete coupled design set $h=1/2$, $(X_0,Y_0)=(9/16,1)$, $W_0=1/8$, $\zeta_0=2^{-14}$, and use $(j,n,\sigma)=(1,0,+1)$. On a small chart $|p-1/2|<1/64$, hence $3/64<X_0-p<5/64$. Other layers are at least a unit vertically away. On layer 1 consecutive sites have alternating gaps $2a(h+r)$ and $2a(1-h-r)$; shrinking around the seed keeps both, for example, above $3/4$. Thus every other site lies strictly outside the enlarged cut. The chart, not an observed rank label, establishes isolation over the whole infinite lattice.

For later use put $f(p)=(1,j,-p)$. Multiplying \eqref{eq:lattice} by $b$ gives
\begin{equation}\label{eq:raw}
 f(p)\theta=-2n-\sigma(h+r),\qquad
 f(p)(\theta'-\theta)+\sigma(r'-r)=b'(p'-p).
\end{equation}
The third entry is $-p$, \emph{not} $-X_0$. The row may therefore depend on the specimen.

\begin{theorem}[Exact survivor criterion]\label{th:rank}
Fix the half-seed apparatus above, a nonempty admissible mask family with pairwise twelve-slot overlap, and an attainable injective rank assignment. In the mixed case assume the trusted raw head is used at tolerance $\zeta=0$. For any finite installed set of at least three optical stations in the sufficiently small positive nominal band, there is a nonempty open box
\[
 \mathcal C_d=\{ |\gamma|,|v|,|b-1|,|r|<d\},\qquad d>0,
\]
on which the following criterion is necessary and sufficient. For every world in the box and each pair of nominated optical faults $a_0,b_0$ (possibly equal), the surviving rows $u_i$, $i\notin\{a_0,b_0\}$, span $\R^3$ after adjoining $f(p)$ if the trusted raw head is included. In the optical-only case no row is adjoined. The finite band depends on $h,D$; the common box can depend on the installed stations.
\end{theorem}

\begin{proof}
The single-station result (Theorem~\ref{th:row} below) ensures on a common box that any two honest fits agree on $t_i$ and $r$. Finiteness lets us intersect the station neighborhoods and the raw isolation chart. At least one optical survivor fixes $r$. The shared optical rows annihilate $\Delta\theta$. In the mixed case $\zeta=0$ gives $p'=p$, so \eqref{eq:raw} adds $f(p)\Delta\theta=0$. Full span gives $\Delta\theta=0$.

Conversely, at any interior world admitting a failed rank test choose $d_*\ne0$ annihilated by the survivors and by $f(p)$ if present. Keep $r$ fixed, put $\theta'=\theta+\lambda d_*$, and take sufficiently small $\lambda\ne0$ to stay in the open box. Now all surviving $t_i$ agree \emph{exactly}. Where present, $f(p)\theta'=f(p)\theta$, so $(b'>0)$ the actual rival cell still has coordinate $p$, not merely the same derivative. The raw singleton is valid in both.

For any effective $A,B$ on a common row reset the rival gain to $g'=A(b')^2$ and its zero after centering the kernel to $B-At_i^2$. The two limb energies then coincide term by term, as do their chosen weights and common blur. One can, in particular, use balanced positive weights at every accepted rank. Nonzero $x+r$ and positive pose guarantee nondegenerate doublets; choose the same admissible assignment. This realizes a common optical row, not just a common abstract pose. On an index nominated bad only by the first world use a row from the second; do the opposite on an index nominated bad only by the second. If both exempt one index, any row there suffices. This constructs \emph{one} full tape accepted by distinct worlds and proves necessity.
\end{proof}

\section{Sharp layouts}\label{sec:counts}
Three optical rows span precisely when their $(\ell,z)$ positions are noncollinear. With no fault, a noncollinear triple already suffices. Correcting one unknown fault requires noncollinearity \emph{after any two deletions}, not after deleting whichever station happens to look least plausible. Figure~\ref{fig:design} illustrates the role of the extra constraint.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.77cm,y=.60cm,font=\small,station/.style={circle,fill=ink,inner sep=2.3pt}]
\begin{scope}
\node[anchor=west] at (-.2,3.0) {\textbf{Optical only}};
\foreach \y/\name in {0/0,1.65/1}{\draw[gray!65] (-.2,\y)--(4.8,\y);\node[left] at (-.25,\y) {$\name$};\foreach \x in {.65,1.8,2.95}{\node[station] at (\x,\y) {};}}
\node[anchor=west,text=ink] at (-.2,-.78) {three on each layer};
\end{scope}
\begin{scope}[xshift=6.55cm]
\node[anchor=west] at (-.2,3.0) {\textbf{With an exact trusted range}};
\foreach \y/\name in {0/0,1.65/1}{\draw[gray!65] (-.2,\y)--(4.95,\y);\node[left] at (-.25,\y) {$\name$};}
\foreach \x in {.65,1.8,2.95}{\node[station] at (\x,0) {};}
\node[station] at (.3,1.65) {};
\draw[amber,thick,fill=white] (4.1,1.65) circle (3pt);
\node[text=amber,above] at (4.1,1.69) {$p$};
\node[anchor=west,text=ink] at (-.2,-.78) {three on layer 0, one on layer 1};
\end{scope}
\end{tikzpicture}
\caption{Horizontal position is schematic; vertical labels are layers. Filled points are optical stations. The open circle is the inferred site position (not another optical station and not the reader). In the right layout any two surviving optical points form a triangle with the open circle.}\label{fig:design}
\end{figure}
\begin{corollary}[One-fault station minima]\label{th:counts}
For a common positive optical scale $e$, on a common nonempty box $\mathcal C_d$ with $h=1/2$, take $D=\{-8,\ldots,8\}$, $N=14$ and allow every choice and ordering of $H=13$ accepted slots. Use the trusted raw head at tolerance $\zeta=0$ in the mixed design. The three minima in Table~\ref{tab:main} hold for this same observation relation. The predecessors fail for every admissible positive-pose layout of the indicated size.
\end{corollary}
\begin{proof}
Since $13+13-14=12$, the required common evidence is guaranteed, and $17\ge13$ permits genuinely different rank assignments. The first layout uses $(\ell,z)=(0,-je),(1,-je)$ for $j=1,2,3$. Any four survivors include two distinct positions on one layer and one on the other. The same construction works on any two distinct prescribed integer layers, after shrinking the chart. Five stations on two layers cannot work: at most two are on the less populated layer, and exempting those leaves only one layer. This obstruction also holds for coincident poses and for any chosen two layers.

For free layers take $(i,-e(1+i^2))$, $i=0,\ldots,4$. A line meets this parabola in at most two points, so any three survivors span. Four unrestricted stations leave only two survivors if rival faults differ. For the mixed design take $(0,-e),(0,-2e),(0,-3e),(1,-4e)$. If the two remaining points are on layer 0, the raw site is on layer 1. If one is on each layer, the layer-1 optical position is negative while its raw site is positive. Either way the triangle in the augmented set has nonzero area. With only three optical stations a pair of faults can leave one optical row and one raw row: at most two independent constraints, even with $r$ held fixed. The null perturbations in Theorem~\ref{th:rank} are admissible for all these lower bounds, without assuming a successful row inverse on a failed design. In each case choose $e>0$ sufficiently small first and then intersect the finitely many boxes and raw margins to choose $d>0$.
\end{proof}

The number $17$ here counts available signed ranks, not measured profiles or calls to a scanner. Fourteen triples are reported, thirteen accepted \emph{in each rival fit}; the two thirteens need not be the same. The construction is a nonvacuous witness rather than an optimal slot or hardware design.

\section{The single-station inverse}\label{sec:optics}
The rank proof is short once the row map is understood. This section and the next prove the row statement, including at a change of rank assignment. It concerns a \emph{pair of fits}; the instrument need not identify the twelve genuine slots in advance.

\begin{theorem}[Anonymous doublets]\label{th:row}
For each fixed $0<h<1$ and finite $D\subset\Z$ there exists $E>0$ with the following property. For each $0<\tau<E$ there exists $\delta(\tau)>0$ such that if
\[
 |t-\tau|,\ |t'-\tau|,\ |r|,\ |r'|<\delta(\tau)
\]
and two positive-gain fits agree on twelve jointly genuine triples, then $(A,t,r)=(A',t',r')$. The two injective maps from the shared slots into $D$ need not agree or be known; the radius works for all such pairs and all strictly positive limb weights. The statement is conditional on twelve slots existing, not on a prescribed ordering of the observed centroids. The aperture and radii are existential, not universal numerical tolerances.
\end{theorem}

\lead{An identity with no divisions}
At a common genuine slot put $X=F^2$, $G=(F')^2$, $d=M-M'$, $c=s-s'$, $k_0=(q'-q)/2$. The centroids give $J'=J+d$, and the variances give $W'=W+c$. Substitution into the remaining equations yields
\begin{equation}\label{eq:undiv}
 2dJ=G-X-d^2-c,\qquad k_0=cJ+d(X-J^2+c).
\end{equation}
Eliminating $J$ without division gives
\begin{equation}\label{eq:elim}
 \mathcal E=d^4-2(G+X)d^2+(G-X)^2-4c(G-X)+3c^2+4k_0d=0.
\end{equation}
Indeed substitute the two identities into the right side and expand. This implication is not reversible. When $d=0$ the polynomial also allows $G-X=3c$; the physical equations require $G-X=c$, $J'=J$ and $k_0=cJ$. A decoder that only checks \eqref{eq:elim} need not fit the physical triples.

\begin{lemma}[Aligned ranks]\label{lem:align}
Nine distinct aligned signed ranks determine $A,B,r,2At,s,q$ and the displacements at these slots between positive fits, with positive pose. No numerical separation between the weights and zero is needed.
\end{lemma}
\begin{proof}
Writing the common rank as $x$, $d$ is quadratic in $x$ and the two signed splits are linear. Equation~\eqref{eq:elim} has degree at most eight and nine roots, hence vanishes identically. Its degree-eight coefficient is $(A-A')^4$, so $A=A'$ and $d$ is affine.

Suppose $d$ is nonconstant. Use $d$ itself as coordinate and write the two signed splits $fd+u$ and $gd+v$ with $fg\ne0$. The first equation in \eqref{eq:undiv} becomes
\[
 dJ=P d^2+T d+U,\quad
 P=(g^2-f^2-1)/2,\quad T=gv-fu,\quad U=(v^2-u^2-c)/2 .
\]
Insert this expression in the second equation multiplied by $d$. The resulting polynomial of degree at most four vanishes at nine distinct $d$'s. Its leading, cubic and constant coefficients are respectively
\[
 f^2-P^2,\qquad 2(fu-PT),\qquad U(c-U).
\]
The first two imply $(P+1)^2=g^2$, $gv=(P+1)T$ and $u^2=v^2=T^2$. Hence $c=-2U$, so the constant coefficient forces $U=0$. At any slot with $d\ne0$ one now has $J=Pd+T$ and $(fd+u)^2=J^2$, contradicting $W>0$. No division by a potentially zero sample was used in constructing the polynomial.

Thus $d$ is constant and $2A(r-r')=0$ implies $r=r'$. The degree-four coefficient of \eqref{eq:elim} now forces equal squared split slopes; positivity resolves their signs. With $F=F'$ the coefficient varying with $(x+r)^2$ is $-4(2At)^2d^2$, so $d=0$ and $B=B'$. The undivided equations give the remaining assertions.
\end{proof}

\lead{Filtering candidate masks}
For two ordered assignments write $x_i=h+2n_i$, $y_i=h+2m_i$. Distinct ranks in each assignment have distinct squares: a reflection would require $n_i+n_j=-h$, impossible for $0<h<1$. Define the first fit's unit-gain centroid by
\[
 U_i=(x_i+r)^2+2t(x_i+r)w_i,
\]
and $V_i$ similarly for the rival. The contrast variables $(w_i,w'_i)$ range in the compact cube $[-1,1]^{24}$ for the limiting arguments. At $(t,r,t',r')=(0,0,0,0)$ the gaps between slots $1,2$ are nonzero in each vector. On a neighborhood the gains of any actual fit obey
\[
 \frac{A'}{A}=\frac{U_2-U_1}{V_2-V_1}.
\]
The intercept difference follows from slot 1. Normalize the first gain to one and its intercept and kernel baselines to zero; variance and third differences at slot 1 determine the rival's normalized baselines by the $A^2$ and $A^3$ scaling of its internal contributions. This changes the comparison coordinates; it does not assert that normalized baselines are physical kernels. In particular, no bound on absolute gain, zero or blur was used. The normalized equalities are continuous where the centroid gap is nonzero.

At the fold an attainable mask pair must satisfy the \emph{nominal} relations $x_i^2=P y_i^2+Q$ with a single $P>0$. A negative gain ratio or a nonzero residual in one of these equations excludes that pair on a neighborhood by continuity. This is uniform over the closed brightness cube: all nominal gaps are independent of $w$, and neighborhoods of its points have a finite subcover. There are finitely many ordered assignments from twelve slots into $D$. A common band therefore retains only affine-square pairs. This step filters the \emph{fixed masks}; it does not assert an affine correspondence between arbitrary perturbed centroids.

\lead{A second center, away from zero}
Fix $0<\tau<E$ in this band. At $(t,r,t',r')=(\tau,0,\tau,0)$ consider any normalized attainable fit, including zero-weight limits. Substitute $y^2=(x^2-Q)/P$ in \eqref{eq:elim}, and set $u=x^2$, $L=(2A\tau)^2$, $L'=(2A'\tau)^2$. Then $d=e_0u+\eta$, $G-X=g_0u+b_0$, $G+X=s_*u+i_0$ with
\[
 e_0=A-A'/P,\quad g_0=L'/P-L,\quad s_*=L'/P+L>0 .
\]
A quartic in $u$ vanishes at five distinct squares. Its fourth coefficient gives $e_0^4=0$; next the second gives $g_0^2=0$; then the first gives $-2s_*\eta^2=0$. Consequently $A'=PA$ and $(A')^2=PA^2$, so $P=1$. The only remaining alternatives are equal signed ranks ($Q=0$, Lemma~\ref{lem:align}) or a translated pair of masks,
\begin{equation}\label{eq:translate}
 x_i^2-y_i^2=Q\ne0.
\end{equation}
In the latter case the physical equations at this center force $B'=B+AQ$, $c=-LQ\ne0$, and all $J_i=J'_i=k_0/c$. The center argument alone does not exclude moving $r,r'$ nearby. That is the point of the next section.

\section{Rigidity at a translated mask}\label{sec:cross}
Fix the twelve paired nodes in \eqref{eq:translate}. Put $v_i=x_i+y_i$; they are distinct and nonzero since
\[
 x=(v+Q/v)/2,\qquad y=(v-Q/v)/2 .
\]
For any polynomial $P_0(v)$ of degree at most twelve, if $L_i$ is the Lagrange basis polynomial of these twelve nodes, then
\[
 \sum_i L_i(0) P_0(v_i)=P_0(0)-[v^{12}]P_0\prod_i v_i .
\]
Indeed subtract the leading coefficient times $\prod_i(v-v_i)$ and interpolate the remainder. For a function $H$ on the nodes set $\Lambda H=\sum_i L_i(0)v_i^6 H(x_i,y_i)$. Multiplying a monomial of total degree at most five by $v^6$ produces a polynomial of degree at most eleven with zero constant, whereas $v^6x^6=(v^2+Q)^6/64$. Hence
\begin{equation}\label{eq:functional}
 \Lambda(x^a y^b)=0\ (a+b\le5),\qquad
 \Lambda(x^6)=(Q^6-\textstyle\prod_i v_i)/64\ne0 .
\end{equation}

\emph{Why the last inequality holds.} Write $s_i=n_i+m_i$, $d_i=n_i-m_i$, $K=Q/4$. Then $K=d_i(h+s_i)$, $v_i=2(h+s_i)$, and the $s_i$ are distinct. Two of these equations force $h$ rational (subtract them; unequal $d_i$ give a rational value for $h$, while equal $d_i\ne0$ force equal $s_i$). Write $h=p/q$ in lowest terms, $q>1$. If $\prod_i v_i=Q^6$ then $\prod (h+s_i)=K^6$. Clearing $q^{12}$ gives
\[
 \prod_i (p+qs_i)=[q d_1(p+qs_1)]^6.
\]
Any prime dividing $q$ divides the right side but none of the factors on the left. This is where the signed lattice, rather than an arbitrary set of conic nodes, enters the interpolation determinant.

\lead{Absorbing the higher terms}
For a nearby pair use $L=(2At)^2$, $L'=(2A't')^2$ and write
\begin{align*}
 d&=\eta+e x^2+R x+S y, & e&=A-A',\quad R=2Ar,\quad S=-2A'r',\\
 G-X&=b_0+g_0 x^2-\beta R x-\beta' S y,&g_0&=L'-L,\quad\beta=L/A,\quad\beta'=L'/A',\\
 G+X&=i_0+s_* x^2+\beta R x-\beta' S y,&s_*&=L+L'.
\end{align*}
These are identities on the conic with $X=L(x+r)^2$, $G=L'(y+r')^2$; the constants are their respective intercepts, e.g.\ $b_0=-L'Q+L'(r')^2-Lr^2$. Substituting in \eqref{eq:elim}, replacing $y^2$ by $x^2-Q$ and applying $\Lambda$ gives the exact relation
\begin{align}
 0=e^2\big[ &(4\eta e-2s_*+6R^2+6S^2)\Lambda(x^6)+e^2\Lambda(x^8)\nonumber\\
            &+4eR\Lambda(x^7)+4eS\Lambda(x^6y)+12RS\Lambda(x^5y)\big].\label{eq:absorb}
\end{align}
This expansion retains degrees six, seven and eight; simply interpolating the whole eliminant in twelve low-degree columns would not be valid. At any feasible translated center $e=R=S=0$. The bracket is $-2s_*\Lambda(x^6)\ne0$ by \eqref{eq:functional}. It stays nonzero nearby, so the measured equalities force $e=0$.

\lead{Eliminating the odd modes}
With $e=0$ the residual on the conic is $P_4(x)+yP_3(x)$, where the subscripts bound degree. Its product with $v^6$ lifts to a polynomial of degree at most ten in $v$. It vanishes at twelve distinct $v_i$ and thus identically. Evaluating the \emph{polynomial identity} at $x_i-y_i$ changes the sign of $y_i$ without requiring reflected data. Since $y_i\ne0$, both $P_4$ and $P_3$ vanish identically. The coefficient of $x^3y$ is $4RS(R^2+S^2-s_*)$, so $RS=0$ on a small neighborhood where $R^2+S^2<s_*$.

For completeness the remaining coefficient argument is explicit. If $R=S=0$, the $x^4$ and $x^2$ coefficients successively give $g_0=0$ and $\eta=0$. Otherwise let $D_0$ be the square of the nonzero mode. The $x^4$, relevant odd ($x^3$ or $x^2y$), and $x^2$ coefficients give
\begin{align}
 D_0(2s_*-D_0)&=g_0^2,\qquad 2\eta(s_*-D_0)=wD_0+u g_0,\nonumber\\
 (2b_0-4c)g_0-2s_*\eta^2+D_0 K_0&=0.\label{eq:mode}
\end{align}
For $S=0$ use $w=u=-\beta$, $K_0=\beta^2-4\beta\eta+6\eta^2-2i_0$; for $R=0$ use $w=\beta'$, $u=-\beta'$, $K_0=(\beta')^2+4\beta'\eta+6\eta^2-2i_0+2Q(s_*-D_0)$. Substituting the first equation into the second gives $\eta=g_0 H$ with $H=[w g_0/(2s_*-D_0)+u]/[2(s_*-D_0)]$. The last equation in \eqref{eq:mode} reads
\[
 g_0\{2b_0-4c+g_0[K_0/(2s_*-D_0)-2s_* H^2]\}=0.
\]
At a feasible translated center $b_0=c=-LQ\ne0$ and $g_0=0$, so the bracket does not vanish nearby. Hence $g_0=0$, then $D_0=0$, contradicting a nonzero mode. This proves $e=R=S=g_0=\eta=0$ at all nearby physical fits. In particular $r=r'=0$, $A=A'$, $L=L'$ and, since $t,t'>0$, $t=t'$. Undivided equations still give $B'=B+AQ$, $s-s'=-LQ$ and constant shared $J$.

\begin{proof}[Completion of Theorem~\ref{th:row}]
For each surviving nominal mask pair at a fixed sufficiently small $\tau>0$, inspect the normalized closed-cube fits at $(\tau,0,\tau,0)$. An infeasible point remains infeasible by continuity (or failure of a positive gain ratio at nonzero gap). Feasible aligned points use Lemma~\ref{lem:align} on positive fits; feasible translated points have precisely the strict margins used in \eqref{eq:absorb} and \eqref{eq:mode}. These alternatives cover the compact cube, including its endpoints as possible limits; positivity is only required of the actual observations. Finite subcovers and the finiteness of the ordered mask pairs give one radius for the fixed offset. Restricting to the twelve common reported positions establishes the result regardless of what the other slots contain.
\end{proof}

\section{What is and is not determined}\label{sec:limits}
\lead{An actual label ambiguity}
The translated alternative is not merely a root-counting precaution. Here is an explicit finite-roster example distinct from the counting fixture. Set $h=1/2$, $T=3465$, $Q=2T$. For
\[
 j\in\{3,7,11,15,35,55,63,99,231,315,495,1155\}
\]
let $s_j=(j-1)/2$, $d_j=T/j$, $n_j=(s_j+d_j)/2$, $m_j=(s_j-d_j)/2$. These are integers since $j\equiv3\pmod4$ and $d_j$ is odd. Then $4(n_j-m_j)(h+n_j+m_j)=2T=Q$. The $m_j$ are strictly increasing in $j$; equality of two $n_j$ for $j\ne j'$ would require $jj'=2T$, impossible for odd $j,j'$. Choose the finite roster to contain both lists. Use $r=r'=0$, common $A,t>0$, balanced positive limbs ($J=J'=0$), $B'=B+AQ$, and independent centered symmetric kernels with $s'=s+LQ$, $q=q'=0$, where $L=(2At)^2$, $s>0$. Equation~\eqref{eq:triple} then gives identical twelve triples. Both blur variances are positive, but they differ, as do the ranks. This is a direct substitution at any sufficiently small positive $t$; it neither requires nor shows that a twelve-point translation occurs in the seventeen-rank design.

\lead{Trust, sign and model limits}
If the only range row can itself fail, it can be bad in both fits and supplies no guaranteed constraint. At a centered reader, squaring instead of a signed displacement can also invalidate the mixed rank argument. For example put all optics on layer 0 with $m=r=0$, $a=1$, and take $k=\pm\varepsilon$; the optical rows coincide. A reader at $(h,1)$ gives the same range $\varepsilon^2$ in both worlds on a sufficiently small isolated-site chart. The off-center and side conditions in Section~\ref{sec:rank} rule out precisely this alternative.

The results concern noiseless real-valued triples. The mixed rank criterion and station counts additionally require zero raw tolerance. The positive-tolerance bound on the isolated raw site does not supply an exact mixed identification criterion or a noisy optical inverse. The exact design scale does not certify achievable resolution, shot count, station fabrication, component extraction, a numerical threshold or an efficient decoder. Nor does identifying the specimen validate uninspected reports from a different instrument. Six and five count optical stations only; four plus one counts two distinct resources. We do not exchange them at a stipulated price, minimize the number of jointly genuine slots, or give a fault theorem for other resource budgets.

\lead{Relation to previous work}
Fawzi, Tabuada and Diggavi~\cite{fawzi} characterize correctable corrupted sensor coordinates of a linear dynamical system by a support condition with a factor of two. Our two rival loss nominations use the same distance principle. What must be proved here is that an anonymous nonlinear optical record, with independent electronics, has exactly the needed shared affine information, including the physical converse at rank loss. Tsakiris and Peng~\cite{hom} study a linear subspace under a finite family of linear transformations. Here each rank assignment gives a nonlinear moment model and a change of assignment can preserve the data with a nontrivial variance shift. Linearity of the \emph{recovered} poses does not make the input triples shuffled linear measurements.

Porter, Oudmaijer and Baines~\cite{porter} infer binary-source fluxes from total flux, centroid and width; recovery of information from unresolved sources through low-order summaries is not itself new. Améndola, Faugère and Sturmfels~\cite{mom} study polynomial recovery from moments of Gaussian mixtures. In contrast, no Gaussian law, common brightness, or recorded total flux is required here; the same finite lattice geometry couples multiple triples under unknown common blur within a row. Juhás et al.~\cite{liga} reconstruct periodic structures using experimentally determined pair distributions. Their observables are internal pair distances, not a calibrated external reader and layer-isolated doublets. These comparisons locate the claim rather than establish priority or imply an improvement on those instruments.

\section*{Formal companion}
The archived technical companion records the Lean sources for the exact apparatus results, environment pins, a replay script and a scope map. This manuscript deposit does not include the companion. In particular, \code{concrete\_raw} uses zero tolerance in the exact common-record interface. The positive-tolerance estimate concerns the raw coordinate only. The table identifies the relevant declarations.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.59\linewidth}@{}}\toprule
Mathematical statement & Entry points in namespace \code{U5}\\\midrule
Shared slots and the row inverse & \code{pairwise\_genuine}, \code{compare\_anonymous}, \code{anonymous\_donor}\\
Aligned and translated cases & \code{aligned\_nine}, \code{physical\_translated}, \code{near\_fold\_roster}\\
Range and physical realizability & \code{entire\_lattice\_isolated}, \code{concrete\_raw}, \code{anonymous\_available}\\
Necessity, sufficiency and counts & \code{splice\_iff}, \code{coupled\_rank\_test}, \code{coupled\_fixture}\\\bottomrule
\end{tabular}
\end{center}
The geometric conclusions are stated in the ideal moment-and-range relations of Section~\ref{sec:model}; signal extraction, sampling distributions, and statistical uncertainties are not formalized. The illustrative $T=3465$ example above is an elementary additional calculation, not a new named Lean theorem.

\section*{Research contributions and AI involvement}
Mark Gladden directed the research at EQP AI, selected the problems, developed research and validation methods, and oversaw the work. OpenAI models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The paper presents written proofs and distinguishes them from the scoped Lean checks described above. Some parts of this contribution, but not all, have been checked and understood by a human.

\end{document}